\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref,enumitem,array}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{problem}{Problem}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\title{Effect Algebras: Partial Addition, Convexity, Representation, and Quantum Measurement}
\author{Joaquim Reizi Higuchi\\[3pt]\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small ORCID: \href{https://orcid.org/0009-0006-1392-3770}{0009-0006-1392-3770}}
\date{25 December 2026, v0.6.2; private author-approval draft}
\begin{document}
\maketitle
\begin{abstract}
Effect algebras give a partial-algebraic framework for unsharp quantum events. We review axioms, embeddings and congruences, presentations, product and block constructions, interval representation, partial equational logic, finite classification and recognition, completion, and categorical duality. Separate chapters address states, probability, measurement, composition and quantum information. We give proofs of the finite order-determining-state embedding criterion, operator effect Gleason-type representation in finite dimension, and binary qubit compatibility; compare the assumptions of sharp--meager reconstruction, observable existence, and tensor results; and isolate unresolved order-reflecting and matrix-order gluing targets. Ordinary finite EA embeddability into effects is decidable by rational linear programming, but this does not solve sharp marked diagram realization or dimension-uniform operator refinement. Recent internally audited work is presented with explicit restricted scope and publication status.
\end{abstract}
\noindent\textbf{MSC 2020:} 06C15, 81P15, 81P16, 18C15.\\
\textbf{Keywords:} effect algebra; partial sum; convex cone; strong embedding; POVM; joint measurability; categorical representation.
\tableofcontents
\clearpage
\section{Historical orientation and scope}
The move from quantum propositions to effects replaces the Boolean operation of disjoint union by a partial operation describing when two outcomes can be coarse-grained. An unsharp effect may be repeated nontrivially. This changes the carrier, its morphisms and state spaces. The difference-poset construction of K\^opka and Chovanec \cite{EA-Dposets} and the effect-algebra formulation of Foulis and Bennett \cite{FB} arose in 1994. The former's Proposition 1 derives nested differences and cancellation, and its Theorem 1 obtains probability measures by composing states and observables. The 1998 convex representation \cite{EA-GP} identifies a further structure, rather than proving every effect algebra convex. Subsequent work separates homogeneous block geometry \cite{EA-JencaBlocks}, state representation \cite{EA-FiniteQuantum}, and monadic constructions \cite{EA-Kalmbach}. The universal tensor product \cite{EA-Lachman} gives a particularly useful recent example of the difference between a categorical universal property and an operator model. Four layers are distinguished: abstract partial algebra, ordered-group or ordered-vector-space intervals, operator intervals with matrix orders, and physical operations/composites with completely positive maps and instruments. A theorem about one does not automatically transfer to the next. The source audit concentrates on theorem and proof passages; historical sources lacking accessible full text are not included in the counted corpus.

\section{Axioms and induced order}
\begin{definition}
An effect algebra is a set $E$ with $0,1$ and partial operation $\oplus$ such that: (EA1) if $a\oplus b$ is defined then $b\oplus a$ is defined and equal; (EA2) if $a\oplus b$ and $(a\oplus b)\oplus c$ exist then $b\oplus c$ and $a\oplus(b\oplus c)$ exist and have the same total; (EA3) each $a$ has a unique complement $a'$ with $a\oplus a'=1$; (EA4) if $a\oplus1$ exists then $a=0$. We assume $0\ne1$ except where categorical constructions explicitly permit a degenerate algebra.
\end{definition}
From $1'\oplus1=1$ we get $1'=0$, so $1\oplus0=1$. Reassociate $(a'\oplus a)\oplus0$ to get $a\oplus0=a$ by uniqueness of complement. Complement is involutive. Cancellation follows by adding $(a\oplus b)'$ to $a\oplus b=a\oplus c$: if the total is $d$, both $b,c$ are complements of $a\oplus d'$. The derived relation $a\le b$ iff $a\oplus c=b$ for some $c$ is transitive by associativity. If $a\oplus b=c$ and $c\oplus d=a$, cancellation gives $b\oplus d=0$, and adding $1$ to this sum yields $b=d=0$. Thus order is antisymmetric; difference $b\ominus a$ exists exactly when $a\le b$. Appending a complement to a sum, or conversely writing $b'=a\oplus c$ and appending $b$, proves
\[
a\oplus b\ \text{exists}\ \Longleftrightarrow\ a\le b',
\qquad b\ominus a=(a\oplus b')'.
\]
Hence the bounded poset with difference is an equivalent signature \cite{EA-Dposets,EA-PAM}. These axioms are not identities in a total binary signature; adjoining an undefined symbol and arbitrary totalization changes the class.

An element is sharp when its only common lower bound with its complement is 0. An orthoalgebra requires that $a\oplus a$ defined implies $a=0$. If all elements are sharp this follows from $a\le a'$; conversely a common lower bound $c\le a,a'$ has $c\oplus c$ defined. An OMP adds requirements on joins of orthogonal pairs. These additional axioms are not implicit in EA; a scalar interval contains repeatable nonzero effects. We distinguish these structural separations from a formal proof of independence of every individual EA axiom.

\section{Typical models and separating examples}
Finite scales $\{0,1/n,\ldots,1\}$, Cartesian products, disjoint joins in Boolean algebras, horizontal sums and ordered-group intervals $[0,u]_G$ are basic examples. For a Hilbert space $H$, $E(H)=\{A=A^*:0\le A\le I\}$ is an EA with sum when $A+B\le I$. Sharpness is equivalent to projection: if $P^2=P$ then subordinate positive operators of both $P,I-P$ have disjoint supports and vanish. If $A$ is not a projection, the nonzero operator $A(I-A)$ is positive and below both $A,I-A$. Two summable effects need not commute, and $I/2\oplus I/2=I$. De Groote \cite[Prop.\ 3.2, Thm.\ 3.1]{EA-SpectralOrder} obtains a boundedly complete lattice on the self-adjoint part of a von Neumann algebra with spectral order; this is not the ordinary effect order.

Riesz decomposition (RDP) requires $a\le b\oplus c$ to split as $a=b_0\oplus c_0$ with $b_0\le b,c_0\le c$. Homogeneity restricts this to $a\le b\oplus c\le a'$. In $\mathbb C^2$ let $P,Q$ be distinct nonorthogonal rank-one projections and $R$ a third distinct rank-one projection. Take $b=tP,c=tQ$ with $0<t<1/2$. Since $P+Q$ is invertible, some $\epsilon>0$ gives $a=\epsilon R\le b+c\le I-a$. Any positive $b_0\le a,b$ has support in distinct line intersection and is zero, likewise $c_0$. Thus operator effects need not be homogeneous; orthoalgebras and lattice EAs are \cite{EA-JencaBlocks}. Atomicity is also distinct from sharp atomicity: Olej\v cek \cite[Prop.\ 2.2]{EA-SharpFractal} uses constrained dyadic step functions to construct an atomic Archimedean lattice EA with atomless sharp part. The meet must be adjusted on whole dyadic cells, and Boolean sharp refinements retain arbitrary depth.

\section{Subalgebras and strong embeddings}
A morphism preserves $1$ and defined sums, hence complements and order. Reflection of sum domains is equivalent to reflection of order by $a\oplus b$ defined iff $a\le b'$. An injective morphism can fail both. The following exact reduction is fundamental.
\begin{theorem}
For a nondegenerate finite EA, strong embedding into an operator effect interval, existence of an order-determining real-state family, and strong embedding into a finite Cartesian power $[0,1]^m$ are equivalent. Recognition of the property is decidable by rational linear programming. Sharp labels are not required to map to projections.
\end{theorem}
\begin{proof}
For the first implication vector states separate operator nonorders: $A\nleq B$ implies $\langle(A-B)\xi,\xi\rangle>0$ for some unit $\xi$. For the second choose one witness state for each $a\nleq b$. Evaluation on this finite family is unital and additive, reflects order and therefore reflects sum domains; injectivity follows from antisymmetry. Diagonal matrices give the last implication. For the algorithm use $s(1)=1$, $s(x)\ge0$ and $s(a)+s(b)=s(c)$ for every defined sum. For each nonorder maximize $s(a)-s(b)$ on this compact rational polytope and require a strictly positive maximum.
\end{proof}
This is the finite fuzzy-set characterization of \cite[Thm.\ 3]{EA-FiniteQuantum}, expressed as a recognition test. At most $n(n-1)$ states suffice for $n$ labels. It does not minimize matrix dimension, preserve prescribed state lifts, or provide a sharp embedding. In particular the strong embedding question for finite EA into ordinary effects must not be confused with the corresponding question for finite OMP into projections.

\subsection{Finitary dual certificates for the order-determining condition}
The state criterion has a useful exact certificate form. Enumerate the elements by $x_1,\ldots,x_n$ and write $L s=b$ for the system of unit and sum constraints; all entries of $L$ and $b$ are integers. For each directed nonorder $x_i\nleq x_j$ take the linear objective $c=e_i-e_j$. Assuming the polytope $P=\{s\ge0:Ls=b\}$ is nonempty, its dual program is
\[
\min_{\lambda}\ b^\top\lambda
\quad\text{subject to}\quad L^\top\lambda\ge c.
\]
The objective minimum equals $\max_{s\in P}c^\top s$ by LP duality; the primal is compact by the complement rows. A certificate that no state witnesses the prescribed nonorder is therefore an explicit rational $\lambda$ with $L^\top\lambda\ge c$ and $b^\top\lambda\le0$. Multiplying by $s$ proves $s(x_i)-s(x_j)\le0$ for every state. If $P$ is empty, the corresponding Farkas certificate is $\lambda$ with $L^\top\lambda\ge0$, $b^\top\lambda<0$. These certificates differ: the latter denies any state while the former may coexist with many distinct states.

This formulation explains the relationship between finite state shadows and the existence of scalar realizations. For a finite family of labels $D\subseteq E$, let $\pi_D$ be coordinate restriction of $P$. The projected polytope can lose facets or acquire them under extrapolation. Knowing each one- or two-coordinate projection need not characterize the entire joint polytope: the probability distributions on $\{0,1\}^3$ supported on even-parity words and odd-parity words have identical uniform one- and two-coordinate projections but disjoint supports. This is an elementary illustration of marginal information loss, not a claim about two specific EA state spaces. To use it in an algebraic counterexample one must encode the relevant joint constraints in a legitimate EA table.

Conversely an exact equality of restrictions $\pi_D(P)=\pi_D(P')$ transfers any order test on pairs of labels in $D$. If $x,y\in D$ and all states constrain $s(x)\le s(y)$ in one model, the same inequality holds in the other, regardless of whether their full state spaces agree. This is the reason scope-limited state-shadow transfer can be a powerful theorem without implying a strong embedding of the entire ambient algebra. For arbitrary finite tables the LP condition is mathematically complete; a research question about uniform local proof complexity must fix what type of derived certificate is permitted (e.g., bounded support on context blocks, bounded-width propagation, or bounded proof depth). Otherwise Farkas multipliers using all contexts already settle the finite recognition problem.

\subsection{A separation calculus for prescribed label maps}
Suppose a finite EA admits a specified injective unital additive map $f:E\to[0,1]^m$. Its coordinate states may fail to reflect order. If $S(E)$ denotes the full state polytope, an order-reflecting extension preserving the original coordinates exists precisely when $S(E)$ is order determining: append one witness coordinate for each remaining nonorder. The extension is
\[
\widetilde f(x)=(f(x),s_1(x),\ldots,s_k(x)).
\]
This preserves the given projection onto the original coordinates, not necessarily a fixed physical dilation of the original effects. If the original $f$ takes values in noncommuting matrices, appending a scalar diagonal summand is also a legitimate way to retain the original matrix block while correcting false orders: a block-diagonal inequality holds iff every block inequality holds. It cannot correct a violation already present in the original map (for example a required projection mapped to a genuinely unsharp operator). Specifically, a block-diagonal matrix $A\oplus D$ is a projection only if both $A^2=A$ and $D^2=D$. The dimension cost of preserving an original physical matrix block is consequently a different parameter from the minimal dimension of a free realization.

\section{Morphisms, congruences and quotients}
A relation compatible with existing sums need not yield a quotient EA: the domain of new sums, their uniqueness and existential associativity must be justified. On a lattice EA, associated basic algebras use total operations derived from lattice operations and difference. Pulmannová and Vinceková \cite{EA-BasicCong} relate the congruences under the additional lattice assumptions; the ideal criteria in \cite{EA-Preideal,EA-CIQuot} control the quotient in lattice and CI languages. These are not assertions about arbitrary partial quotient tables. The universal group provides a separate obstruction: labels identified by every morphism to an abelian group cannot be distinguished by an interval-group realization. The group functor identifies tensor groups under hypotheses in \cite[Thm.\ 5.1]{EA-Lachman} but is not an equivalence with an abelian-group variety.

\subsection{Order reflection and closure under ambient differences}
Let $f:E\to F$ be an injective morphism. If it reflects order, its image is closed under each ambient difference between comparable image elements: for $f(a)\le f(b)$ we have $a\le b$, and $f(b)\ominus f(a)=f(b\ominus a)$. It is also closed under all ambient sums of image elements, since $f(a)\oplus f(b)$ being defined implies $a\oplus b$ is defined. Conversely if the image has no new sums in the ambient algebra in the sense that whenever $f(a)\oplus f(b)$ exists the source sum exists, reflection of order follows from $f(a)\le f(b)$ iff $f(a)\oplus f(b')$ exists. Merely claiming that $f(E)$ is a subset closed under ambient sums does not ensure the source sum exists; it may only ensure there is some source $c$ with $f(c)=f(a)\oplus f(b)$. This distinction is relevant to reconstructing partial domains from diagrams.

For example, take the four-element Boolean EA and map its two nontrivial atoms into $[0,1]$ as $1/3,2/3$. This is injective and preserves the specified disjoint sums. The image $\{0,1/3,2/3,1\}$ is closed under the ambient defined sums, but the source sum of the first atom with itself is not defined. The actual induced ambient partial algebra is a four-element scale, not the Boolean algebra. A morphism can therefore be bijective onto an ambient sub-EA as a set without being an isomorphism of partial algebras. This also illustrates why universal quotient maps acting on totalized signatures require extra care before being read as quotient maps of effect algebras.

\section{Free structures and presentations}
A presentation must distinguish defined-sum equations from forbidden sums and nonorders. Equations imposed in a universal presentation can force collapse. The Kalmbach monad gives free construction over a bounded poset; it does not guarantee a free strong extension of any partial table. Its object $K(P)$ is the set of even chains of a bounded poset, ordered by interval containment, with unit sending $p$ to $[0<p]$ (empty at $0$). A presentation of a partial table requires additional sum relations, and proving preservation of original labels is a separate obligation. The presheaf construction in \cite{EA-Presheaf} gives another structural approach; the expectation monad in \cite{EA-Expectation} treats effect modules and convex state duality. Their underlying categories and free objects differ. An infinite quotient of a finite presentation is not automatically bounded by the input cardinality.

\subsection{A presentation example: forced normalization and collapse}
Consider an abstract effect $a$ with defining relation $a\oplus a=1$. In any numerical model, every state must give $a$ weight $1/2$; in any convex model it is not automatic that $a=1/2\cdot1$ unless the refinement/uniqueness properties of the interval representation are available. In a convex EA they are: map to $[0,u]$ in a real vector space, so $2a=u$. In a nonconvex horizontal sum of two three-element scales, their distinct midpoint elements $a,b$ both satisfy $a\oplus a=b\oplus b=1$. They are neither equal nor separated by any scalar state. The universal group also identifies them after passing to a uniquely divisible rational vector-space representation, but an arbitrary group with torsion need not do so. The example makes precise why universal linearization can be useful while failing to preserve old labels.

A stronger relation demanding two distinct such midpoints to be comparable has no nondegenerate model: $a\le b$, $a\oplus a=1=b\oplus b$ imply $a=b$, because $a=a'$ and $b=b'$, and complement reverses order, hence $b\le a$. Thus a purely order-theoretic constraint is sufficient for collapse in this case, without any numerical state assumption. It is a small example of the difference between syntactic finite presentation, satisfiability and faithful realization with nonorders.

\section{Products and pastings}
Cartesian products have coordinatewise defined sums. Horizontal sums identify units and zeros, preserve sums within each summand, and prohibit nontrivial cross-sums. The latter are not unrestricted amalgams. A state on a horizontal sum restricts to normalized states on every constituent; a stateless factor obstructs existence. Tensor products require different universal properties (Section~\ref{sec:composition}). Gudder and Greechie \cite{EA-Counter} illustrate why the convention on degenerate algebras matters. Partial-monoid extensions \cite{EA-PAM}, group measure decomposition \cite{EA-GroupDecomp}, and the lexicographic pseudo-EA construction \cite{EA-PseudoLex} provide other controlled extensions. Noncommutative pseudo-EAs have two complements; the commutative tensor or interval reasoning must not silently erase that distinction.

\section{Centers, blocks and sharp--meager reconstruction}
Internal compatibility requires finite families to have orthogonal covers in the specified carrier. Homogeneity yields maximal internally compatible sets containing $1$ as blocks with RDP \cite[Thms.\ 3.5,3.11]{EA-JencaBlocks}. Block formation, extensions of homogeneity and state behavior in five-block examples \cite{EA-PulmBlocks,EA-GenHom,EA-FiveBlocks} show why maximal compatible charts are useful but not direct factors. The following finite calculation explains why RDP gives more than pairwise overlap information. If $a_1\oplus a_2=b_1\oplus b_2$, RDP splits $a_1=c_{11}\oplus c_{12}$ with $c_{11}\le b_1,c_{12}\le b_2$. Define $c_{21}=b_1\ominus c_{11}$ and $c_{22}=b_2\ominus c_{12}$. Associativity allows the four elements to be regrouped, so $a_1\oplus(c_{21}\oplus c_{22})=b_1\oplus b_2=a_1\oplus a_2$. Cancellation gives $a_2=c_{21}\oplus c_{22}$. Thus RDP is equivalent to a $2\times2$ refinement matrix law. The converse follows by writing the inequality hypothesis $a\le b_1\oplus b_2$ as an equality $a\oplus((b_1\oplus b_2)\ominus a)=b_1\oplus b_2$ and taking the first row of the matrix. Iterating binary splits proves a finite matrix refinement for any pair of finite summable families with equal total. One can first split the first row across the columns, subtract it from each column, and induct on the remaining rows; all these subtractions are defined by construction.

RDP therefore implies existence of a joint refinement of any two finite partitions of the unit, and induction of any finite number: refine the running joint partition against the next partition, and then coarse-grain along old fibers. It follows that all finite families of effects are internally compatible in an RDP algebra when each effect is augmented to its binary partition with complement. In the homogeneous block case we may apply this construction inside a block once membership has been rigorously established. Its proof does not construct a joint refinement of arbitrary operator marginals because the required splitting fails for nonhomogeneous Hilbert effects.

Sharpness interacts strongly with RDP. Suppose $a$ is sharp in an RDP EA and $b$ is any element. Since $b\le1=a\oplus a'$, RDP gives $b=x\oplus y$ with $x\le a,y\le a'$. This decomposition is unique: if $b=\widetilde x\oplus\widetilde y$ is another decomposition in the specified intervals, use the two-by-two refinement law. The off-diagonal entries are below $a$ and $a'$ and hence vanish by sharpness; the diagonal entries identify the two decompositions. Every $x\le a,y\le a'$ has a defined sum since $y\le a'\le x'$. The direct product map $(x,y)\mapsto x\oplus y$ is therefore bijective. It preserves and reflects the induced order: if $b\le d$ add a residual $z$ and split it across the same two intervals. To justify component order directly, refine the equality $b\oplus z=d_a\oplus d_{a'}$, split $b$ into the first-row components and use uniqueness; this proves $b_a\le d_a,b_{a'}\le d_{a'}$. Conversely component inequalities yield the global order by adding their residuals (the two residuals lie in complementary intervals). Sum reflection now follows by the order-and-complement criterion, with complements in the two interval factors given by differences from their respective units. Consequently any sharp element in an RDP EA is central. This argument exhibits the mechanism: refinement eliminates cross-transfer across a sharp boundary. Without RDP the two-by-two refinement matrix may not exist; sharp Hilbert projections are typically not central in the full operator effect algebra.

A central element $c$ yields a direct product split into $[0,c]$ and $[0,c']$, with unique components and reflected summability. It is not merely sharp. The sharp-central results and counterexamples \cite{EA-SharpCentral,EA-AtomicNonCenter,EA-CentralAtoms} are relevant: Kalina's Thm.\ 2.1 has central atoms with join 1 in the center but no ambient supremum. Infinite decomposition requires compatibility of ambient and central joins.

For sharper reconstruction take $S(E)$ the sharp part, $M(E)$ the meager part (no nonzero sharp subordinate), and fibers $h(s)=\{m\in M(E):m\le s\}$. The triple representation theorem \cite[Thm.\ III.2]{EA-TRTHom} reconstructs the mixed sum through a maximal sharp portion consumed by two meager elements, removing its contribution before forming the meager residue. The orthocomplete version \cite[Thm.\ 4.4]{EA-TRTOrth} verifies the hypothesis for homogeneous, meager-orthocomplete, sharply dominating structures using interval and block lemmas. Sharp domination produces a sharp plus meager decomposition; the fibers determine which meager components can be combined or subtracted. Neither carrier alone provides these incidence data. The general Hilbert effect algebra in dimension at least two is not within the homogeneous hypothesis.

\section{Representation and convex geometry}
For ordered-group intervals, the distinction between an arbitrary abelian-group interval and an interpolation group interval is substantial. In \cite[Thm.\ 3]{EA-PAM} a directed partial abelian monoid with RDP embeds in an interpolation group under the stipulated partial order; the splitting of a sum into matching pieces is what permits a coherent ambient group. Atomic interval structure with RDP is studied in \cite{EA-AtomicRDP}. In the noncommutative analogue, the lexicographic structure theorem \cite[Thms.\ 4.1--4.2]{EA-PseudoLex} is for strong $n$-perfect pseudo-EAs and directed torsion-free groups satisfying the specified refinement law, not all pseudo-EAs.

The convex case is richer. The scalar operation by $[0,1]$ satisfies scalar associativity, a unit law, distribution over summable pairs and $\lambda a\oplus\mu a=(\lambda+\mu)a$ when $\lambda+\mu\le1$. Gudder--Pulmannová \cite[Thm.\ 3.1]{EA-GP} prove that every convex EA is affinely isomorphic to a generating interval $[0,u]$ in a uniquely associated ordered real vector space. Their proof builds a cone of rescaled pairs $(r,a)$, identifying pairs when a common rescaling into the interval gives the same element. A sum of two such pairs is obtained by first rescaling both into a common interval with admissible total and then multiplying back. The vector space is obtained by taking differences of cone elements. This explains both the uniqueness and the dependence on scalar multiplication.

The theorem has no Archimedean or matrix-order conclusion merely from convexity. If the cone is closed, pointed and generating in finite dimension, the order is determined by normalized positive functionals. However, a scalar order is not the same as a matrix order. Transpose on complex $2\times2$ self-adjoint matrices preserves the positive cone, units, scalar operations and addition; it is an effect isomorphism. It does not preserve positivity of blocks at level two: the partial transpose of the positive rank-one projector onto $(e_1\otimes e_1+e_2\otimes e_2)/\sqrt2$ is half the swap operator, with eigenvalue $-1/2$ on the antisymmetric line. Thus no scalar EA argument can by itself characterize complete positivity.

Gudder's finite-dimensional convex analysis \cite{EA-FiniteCEA} distinguishes linear slices of intervals from classical convex effects. A strong finite-dimensional CEA in the author's special terminology is classical exactly under the independent observable-generation conditions of Thm.\ 4.5. The word strong here is not our adjective for order reflection. His context characterization \cite[Thms.\ 3.1,3.3]{EA-GudderCEA} recovers classical models in the one-context spectral case, and Hilbert effects under the specified unitary identifications and transition rules. Spectrality alone does not prove the second representation theorem. Representability by effect tribes and weak representability by blockwise MV-algebras \cite{EA-WeakRep,EA-Tribes} provide additional model classes under monotone completeness, interpolation or difference-meet hypotheses. An image of a function algebra need not itself admit a faithful pointwise representation, so representation and weak block representation must remain distinct.

\subsection{Cone duality with proof-sensitive assumptions}
Let $(V,C,u)$ be a finite-dimensional ordered real vector space with closed pointed generating cone $C$ and order unit $u$. Then for $x\in V$,
\[
x\in C\quad\Longleftrightarrow\quad
s(x)\ge0\quad\forall s\in S(V),
\qquad S(V)=\{s\in V^*:s(C)\ge0,\ s(u)=1\}.
\]
For the reverse implication, finite-dimensional separation gives a nonzero positive functional $f$ with $f(x)<0$ when $x\notin C$. If $f(u)=0$ then for each $v$ choose $t$ with $-tu\le v\le tu$; positivity yields $-tf(u)\le f(v)\le tf(u)$, so $f=0$, contradiction. Normalize by $f(u)>0$. This proves the equivalence and makes the role of the order unit explicit. The evaluation map $v\mapsto (s\mapsto s(v))$ is positive and reflects positivity. Since the cone is pointed, annihilation by all states forces $v=0$. The corresponding closed order-unit interval embeds linearly into affine functions on the compact convex state space.

The operator norm of a self-adjoint matrix is similarly characterized by the maximum absolute value of normalized state evaluations, while the matrix order of a linear subspace is not. If a linear map $T:V\to W$ is a unital isomorphism with matching full state evaluations, the preceding dual characterization proves both positivity and inverse positivity. If instead the prescribed evaluations agree only on a proper subspace $L$, the conclusion on $L$ remains valid (for vectors evaluated in $L$), but outside $L$ the unknown fibers of the state space can change the cone. This precise distinction generates the sharp-span reconstruction question, rather than allowing an arbitrary new cone to count as a sharp counterexample.

The dual cone $C^*$ generally contains infinitely many points and may be nonpolyhedral even when $V$ is finite-dimensional, and its normalized base need not be a simplex. A simplex hypothesis means every point has unique barycentric coordinates in the finite-dimensional polyhedral case; the ray structure of the primal dual pair is then simplicial. By contrast the self-adjoint qubit matrix cone is a Lorentz-type cone: write $A=\alpha I+a\cdot\sigma$, with $A\ge0$ iff $\alpha\ge\|a\|$. Its normalized states are a ball, not a simplex, and mixed states have many decompositions into pure states. This is the explicit geometry behind the distinction between RDP/MV-like state representation and general convex quantum effects.

\section{Equational, partial and quasi-equational theories}
The ternary graph $R(a,b,c)$ records $a\oplus b=c$. Its functionality is Horn, as is $R(a,b,c)\Rightarrow R(b,a,c)$. Existence clauses in EA2 and EA3 require careful partial-equational or first-order syntax. Treating a definedness equality as an unconditional equality of total terms silently introduces a different theory. In a partial algebra the sentence comparing two terms can mean equality whenever both defined, equality with equivalent definedness, or strong equality including undefined values. These choices matter for countermodels.

For the subclass of lattice EAs, the Sasaki product and its residual may be expressed using total operations associated to the lattice and complement. Rafiee Rad--Sharafi--Smets \cite[Thm.\ 3.9]{EA-LatticeLogic} identify the suitable CI-lattice conditions and prove soundness and completeness (Thms.\ 4.5,4.11) by constructing a Lindenbaum algebra. The result concerns a particular logic and signature, not a finite equational basis for all EAs. In the MV case, truncated addition is a total operation but it does not retain the distinction of definedness unless the complement and order are also used. A question about equality of total terms in the MV signature is therefore not identical to a question about arbitrary EA partial sums. The different quotient filters in \cite{EA-CIQuot} and the MV/OML quotient criteria in \cite{EA-BasicCong} demonstrate the importance of specifying the category and signature.

\section{Classification and finite models}
The simplest numerical EA is the finite scale, whose defined sums follow the integers up to the unit. A finite atomic EA may admit many distinct saturated atom decompositions of its unit. Encoding them in a matrix $D$ of nonnegative integer row coefficients is useful, but not every matrix defines an EA. Bińczak's finite matrix presentation \cite{EA-Matrix} gives an algorithm under explicit compatibility conditions to recover the elements and sums, avoiding the false inference that a matrix of unit decompositions alone guarantees associativity. The theorem identifies a finite classification scheme for tables with prescribed admissible decompositions; it is not a classification of all Hilbert-realizable projection lattices.

For a finite atomistic setting, normalized weights on atomic labels can be sufficient to define a state when all alternative decompositions of the same element yield the same weight. A positive solution of the unit equations must therefore satisfy the decomposition equalities as well, unless these follow from the verified table representation. The numerical-event-space viewpoint \cite{EA-Numerical} and the finite quantum EA theorem \cite{EA-FiniteQuantum} use precisely such state data. Distinct states may separate points without determining order; an explicit counterexample will appear in the states chapter. A matrix presentation, scalar solution polytope, order-determining subset and minimal quantum dimension are four separate outputs. Complete classification in the convex case involves additional cone geometry \cite{EA-FiniteCEA} that is invisible to a finite table.

\subsection{Worked finite incidence examples}
For the horizontal sum of two three-element scales, the multiset decompositions of 1 are $2a$ and $2b$. Each gives a separate row of an atom matrix,
\[
D=\begin{pmatrix}2&0\\0&2\end{pmatrix}.
\]
The two nonzero atom labels remain distinct despite the condition $2s(a)=2s(b)=1$. Thus the numerical state equations identify them whereas the underlying multiplicity presentation does not. The relation of multiplicity vectors arising from equal algebra elements must be retained, and it is not the same as equality under state evaluation. For $MO_2$ the atom rows are $(1,1,0,0)$ and $(0,0,1,1)$. The state polytope is an affine square, with the states determined independently by values on one atom of each complementary pair. In the two-dimensional square there are four extremal two-valued states. They separate the labels and determine every directed nonorder, so the standard evaluation into four coordinates is a strong scalar embedding. It is also possible to embed the sharp $MO_2$ in dimension two using two nonparallel nonorthogonal pairs of projections. Comparing these two realizations shows the LP witness count is only an upper bound, not a minimal operator dimension.

For the $n$-element chain the atomic row is $(n-1)$; every element is the specified integer multiple of the one atom. The state is unique and already reflects all orders, so dimension one suffices as an unsharp effect interval. Requiring every element to be sharp would be impossible for $n>2$: the atom is nonzero and can be summed with itself, whereas a nonzero projection cannot be added to itself inside the operator interval. The finite matrix description of \cite[Thm.\ 3.8, Cor.\ 3.9]{EA-Matrix} is therefore not a physical matrix model. One matrix records integer multiplicities and equivalence of decompositions; the other records positive operators and, possibly, projection equations. Their dimensions have no a priori equality.

An additional issue concerns atom labels in non-atomistic infinite EAs. If all positive states agreed on atoms, this need not imply agreement on arbitrary effects without a justified atomic summation theorem and appropriate continuity. The distinction is not a defect of state separation: infinitely generated or non-atomic data may simply not have been included. The atomistic and orthoatomistic hypotheses of \cite{EA-Atomistic}, and state extension by saturated atom multiples in \cite{EA-SharpState}, are thus exactly the kind of additional statements needed before extrapolating a finite atom matrix to an infinite model.

\section{Atomicity, finite properties and completion}
Atomic means every nonzero element dominates an atom; atomistic means each element is the join of the atoms it dominates; orthoatomistic means an orthogonal atomic sum is available. Tkadlec \cite[Thms.\ 3.2,3.7]{EA-Atomistic} isolates disjunctivity and weak orthocompleteness/Archimedean hypotheses that connect these properties. The proof chooses a maximal orthogonal family of atoms and uses the additional order assumptions to identify its sum. The examples in that paper warn against using finite maximal-family intuition unchanged at infinite cardinality. The maximality property and Jauch--Piron states are linked in \cite[Thms.\ 3.4,3.7]{EA-Maximality}; a countable unital family can be combined into a strictly positive-weight state as part of the lattice criterion. That hypothesis is not automatic in arbitrary EAs.

In a lattice EA the MacNeille completion completes the underlying order. The partial sum still needs a definition with the correct domain, and atom multiples and compatibility must be preserved. Rie\v canová \cite[Thm.\ 2.9]{EA-DenseComplete} gives an exact criterion conditional on the completed order carrying a complete lattice EA structure, with preservation of multiples and pairwise atom compatibility controlling restriction of the new sum. Paseka--Rie\v canová \cite[Thm.\ 4.5]{EA-Atomicity} obtain corresponding completed blocks in a block-finite Archimedean atomic case. Almost orthogonality \cite{EA-AlmostOrtho}, modularity and state results \cite{EA-Modular} and uniformly Archimedean atomic MV-EAs \cite[Thm.\ 2.3]{EA-UniformArch} furnish further positive criteria, with genuine limitations. The nonbifull center and atomless sharp examples show why a universal extension based only on completion of the central Boolean algebra cannot be assumed.

\section{Decision problems and dimension}
Finite input table validity is decidable by exhaustive checks of all pairs and triples, the order relation and the complement uniqueness. Given a finite valid table, existence of a state, state point separation, and order determination are rational LP problems. For point separation one tests $s(a)-s(b)$ in both directions; for order separation only the correct directed sign suffices. The finite recognition theorem earlier therefore yields a concrete decidability result without any unbounded operator search. The theorem is not a finite-model property for the universal theory of EAs; nor does it decide validity for arbitrary finite presentations (the resulting algebra might be infinite).
\begin{proposition}
Given a finite EA table, a fixed positive integer $d$, and requirements on named labels consisting of sharpness, designated sums, and strict failures of order or equality, feasibility in $E(\mathbb C^d)$ is decidable.
\end{proposition}
\begin{proof}
Represent each label by a Hermitian matrix of real variables and imaginary skew coordinates. The constraints $0\le A\le I$ are polynomial inequalities via principal minors. A sum equality is polynomial; a required projection imposes $A^2=A$. A forbidden inequality $A\le B$ is a finite disjunction saying some principal minor of $B-A$ is negative. A desired distinction is the strict positivity of the sum of squared coordinate differences. A required sum failure is exactly $I-A-B\ngeq0$. All constraints are first-order over real closed fields. Quantifier elimination decides the existential sentence.
\end{proof}
The same works for real symmetric matrices. Unlike fixed matrix SDP feasibility for ordinary positive marginal data, projection and strict exclusion constraints are not all linear matrix inequalities. The above is a decision theorem and gives no efficient time bound. Searching all $d$ without a dimension bound yields a semidecision for finite-dimensional realizations with sharp requirements, not automatically a negative decision. In contrast the ordinary finite EA case has the polynomial state witness bound, even for unbounded Hilbert dimension. FRT011 (unpublished internal work, discussed in Section~\ref{sec:measurement}) illustrates how dimension changes when sharpness or statistics are added; a uniform finite matrix bound for arbitrary marked sharp data does not follow.

\section{Categories, monads and duality}
Jen\v ca's Eilenberg--Moore classification \cite[Thm.\ 4]{EA-Kalmbach} identifies EA with algebras for the Kalmbach monad on bounded posets. For an even chain $[x_1<\cdots<x_{2n}]$ the action is
\[
(x_2\ominus x_1)\oplus\cdots\oplus(x_{2n}\ominus x_{2n-1}).
\]
The summands are jointly summable because the disjoint intervals refine successive bounded differences. Monad multiplication is symmetric difference of the nested chains; compatibility of the action with multiplication expresses associativity of the partial interval differences. Conversely one recovers the difference from the two-endpoint action. This is classification in the categorical sense, not recognition of Hilbert algebras. Jen\v ca's presheaf approach \cite[Thms.\ 1--3]{EA-Presheaf} uses observables from finite Boolean algebras and a fully faithful right adjoint to encode the EA. RDP is reflected in an amalgamating-span condition in the category of elements, while the OA condition has a parallel-arrow coequalization formulation. The Boolean chart functor contains more than the poset of maximal sharp blocks.

For countable summations, van de Wetering \cite[Thm.\ 34]{EA-VDW} proves the omega-Kalmbach monad characterization via monadicity; categorical probabilities require additional completeness and monoid hypotheses (Thm.\ 36 and Cor.\ 39). A state-morphism EA with RDP may enjoy a different Stone-like duality: Buhagiar, Chetcutti and Dvure\v censkij \cite[Thm.\ 7.9]{EA-Internal} identify the specified divisible/countably interpolating class with suitable Bauer simplex structures and state maps. Fri\v c \cite[Thm.\ 3.4]{EA-DualityEvents} constructs coproducts of generalized probabilistic events by evaluation into a product over all morphisms. Each has a precise choice of objects and arrows; neither is an unrestricted duality of all bare EAs.

Effectus theory gives a unified syntax of probabilistic and quantum computations. Cho \cite[Thm.\ B.4]{EA-Cho} proves a 2-equivalence between effectuses and suitable partial additive categories with effects by passing between total morphisms and lifted partial morphisms. The broader technical results in \cite{EA-Effectus} identify consequences of copying and stipulated sequential axioms. Cho--Westerbaan--van de Wetering \cite[Thm.\ 44]{EA-EffectusDichotomy} shows that normalization in the countably additive setting restricts the scalar monoid to the trivial, Boolean or real unit interval; Thms.\ 48,50 then embed a substate-separated deterministic case into partial functions and Boolean predicates. The predicate EAs may be proper subsets of Boolean algebras. These results put meaningful hypotheses behind the scalar $[0,1]$, rather than assume all EAs have a physical probabilistic model.

\subsection{Comparison of the categorical mechanisms}
A bounded-poset free construction and a state duality address almost opposite directions. Kalmbach introduces a freely generated EA structure on chains, with a universal action that represents the given bounded order in any target EA. State duality starts with existing morphisms to a chosen scalar object and tries to recover the original order or operations from those morphisms. The free side guarantees a unique morphism from a generated object for each appropriate underlying map; it does not require the separating morphisms to exist. The dual side can lose elements whenever all states agree. The midpoint horizontal sum above is a finite example: the two distinguished generators survive as distinct abstract algebra elements but every state agrees on them. Thus a state-space construction cannot simply replace the free presentation if strong algebraic faithfulness is at issue.

The presheaf representation over finite Boolean algebras is richer than scalar-state evaluation. A Boolean observable maps a finite partition with its complete partial-sum diagram to an EA. For any defined finite sum of EA effects, appending a residual complement gives such a chart. Restrictions and change-of-outcome maps track the identity of those partial sums; a single real state gives just numerical values on them. The density and fully faithful adjoint results in \cite{EA-Presheaf} make this statement precise; they do not imply that all consistent numerical assignments to disconnected charts are induced by an actual faithful operator interval. The universal categorical reconstruction recovers a partial algebra, while a physical realization needs positivity at the matrix levels.

The normalization theorem for $\sigma$-effectuses similarly concerns a chosen unit object and its endomorphism scalars. Complete state separation is an independent condition on whether scalar observations determine morphisms, and is much stronger than the existence of normalized states on each object. The classification and duality results above consequently fit into a reusable pattern: first state the signature and category, then identify the morphism family used for reconstruction, finally specify whether that family is faithful, order reflecting, or completely order reflecting. An unproved jump at the last arrow cannot be repaired by invoking the universality of an earlier construction.

\section{Relations to adjacent algebraic systems}
The following diagram is a map of changes of signature and structure, not a chain of full subcategories with every choice of morphism.
\[
\begin{array}{ccc}
\text{Boolean algebra}&\longrightarrow&\text{OML}\\
\downarrow&&\downarrow\\
\text{MV-effect algebra}&\quad&\text{OMP}\to\text{OA}\\
\searrow&&\swarrow\\
 &\text{effect algebra}&\\
 &\uparrow&\\[-2pt]
 & \text{convex effect algebra}\leftarrow\text{operator interval}.&
\end{array}
\]
All arrows forget structure or use the canonical disjoint-sum construction. The MV and OML intersection in the standard lattice interpretation is Boolean. A sequential effect algebra enriches an EA by a total sequential product (for quantum effects $A^{1/2}BA^{1/2}$); forgetting the product loses sequential statistics. A pseudo-EA drops commutativity of the partial operation, and its two difference operations require a different group model. Orthomodular structures are sharp, but no full-state scalar embedding need preserve sharpness. The standard effect interval of a unital JB algebra or a $C^*$-algebra has extra analytic cone and product data. They cannot be recovered from a generic finite partial table. This hierarchy explains why the proof obligation for sharp projection representation is genuinely different from ordinary finite-state EA embedding.

\section{States: existence, separation and representation}
A state is a normalized additive map $s:E\to[0,1]$. No assumption of existence should be built into EA. For the finite case, the state constraints form a compact rational polytope, possibly empty. Bure\v sová--Navara's augmentation example \cite[Prop.\ 3.4]{EA-Stateless} belongs to the OMP subclass: rank equality for the augmented atomic matrix gives a signed state, whereas actual nonnegative solutions can all fail. Thus signed linear consistency is not positive probability consistency. Their subsequent simultaneous extension work \cite{EA-Simultaneous} gives state-extension criteria in compatibility-regular classes; positivity and simultaneous lifting are stronger than agreement with a single overlap. Rie\v canová \cite[Thm.\ 6.2]{EA-FiveBlocks} proves existence for Archimedean atomic lattice EAs with at most five blocks, using sharp elements and a completion/smearing mechanism. No five-block existence conclusion is claimed for a general partial table.

The state space is convex and can possess extremal representations under additional hypotheses. Group RDP and pseudo-EA variants \cite[Thms.\ 4.2--4.4]{EA-PseudoState} give Choquet or Bauer simplex conclusions in the stated cases; the full quantum density matrix state space does not generally have unique decomposition into pure states. Signed-measure decomposition in \cite{EA-PseudoDecomp} uses refinement and ordered-measure bands to separate countably additive and purely finitely additive parts. The group-valued modular measure result \cite[Thm.\ 4.8]{EA-GroupDecomp} similarly invokes Dedekind complete group bands to obtain continuous/discrete components; it is not a decomposition theorem for every scalar state. Habil's convergence theorem \cite[Thm.\ 4.6]{EA-BrooksJewett} for triangular functions on WSIP difference posets requires substantial uniform boundedness assumptions. These results prevent the common confusion of finite additivity with automatic order continuity.

\subsection{Effects versus projections: a Gleason-type theorem}
For finite-dimensional complex $H$ every effect state extends uniquely to a positive linear functional on the self-adjoint part. This elementary result differs from the original projection-lattice Gleason theorem (in particular, it includes qubits).
\begin{proof}
For $A\in E(H)$, additivity gives $s(A/n)=s(A)/n$ and $s(qA)=qs(A)$ for rational $0\le q\le1$. Positivity implies monotonicity, so upper and lower rational sequences yield the same equation for all real $q\in[0,1]$. For positive $B$ choose $\lambda>0$ with $B/\lambda\in E(H)$, and define $f(B)=\lambda s(B/\lambda)$. Scalar homogeneity makes this independent of $\lambda$. For positive $B,C$ normalize with one sufficiently large $\lambda$ to obtain $f(B+C)=f(B)+f(C)$. Differences of positive operators now give a well-defined real linear functional: if $B-C=D-F$ then $B+F=C+D$, and additivity on the cone gives equality of differences. In finite dimension trace duality gives a positive density matrix $\rho$ since $f(I)=1$. Uniqueness follows from the spanning property of positive operators.
\end{proof}
Busch's theorem \cite{EA-Busch} treats normal states using countable additivity in the infinite-dimensional case; without normality one must not assert a trace-density representation there. Caves--Fuchs--Manne--Renes \cite{EA-Caves} develop the finite-dimensional frame-function form and test restricted POVM classes (including suitable qubit trines). Allowing all positive decompositions is the mechanism that makes rational homogeneity elementary. It cannot be transplanted to a finite sharp table where $A/n$ does not exist.

Rie\v canová--Wu \cite[Thm.\ 4.2]{EA-SharpState} gives an extension from order-continuous sharp states in specified sharply dominating Archimedean atomic lattice EAs using saturated multiples $n_a a$ and the division of assigned weights by $n_a$. This does not prove that any state on the sharp skeleton of every effect algebra extends. A different rigorous reconstruction criterion follows when sharp labels span an ordered vector space; we give it below.

\subsection{Sharp reconstruction in finite-dimensional closed order-unit spaces}
Let $E=[0,u]$ in a finite-dimensional real ordered vector space $V$ with closed pointed generating cone and order unit $u$. Every extreme point $a$ of $E$ is sharp: if $0<z\le a,u-a$, then $a-z$ and $a+z$ are distinct members of $E$ with average $a$. The interval is compact and spans $V$ (for every $v$ use the order unit to rescale a translate of $v$ into the interval). By finite-dimensional convexity it is the convex hull of its extreme points, hence
\[
E=\operatorname{conv} S(E),\qquad \operatorname{span}S(E)=V.
\]
In particular a positive codimension intrinsic sharp span cannot occur in the class considered here.

\begin{proposition}
Let $E=[0,u]\subseteq V$, $F=[0,v]\subseteq W$ be finite-dimensional ordered real vector spaces with closed pointed generating cones and order units. Suppose a bijection $h:S(E)\to S(F)$ sends $u$ to $v$ and identifies the full sets of state restrictions on the sharp labels. Then $h$ extends uniquely to a linear order isomorphism mapping $E$ affinely onto $F$.
\end{proposition}
\begin{proof}
The preceding convexity argument proves that both sharp sets span their spaces. For every finite family $a_i\in S(E)$ and real coefficients $\lambda_i$,
\[
\sum_i\lambda_i a_i=0
\ \Longleftrightarrow\
\sum_i\lambda_i s(a_i)=0\quad\text{for every normalized state }s.
\]
Indeed normalized positive functionals separate vectors by closed-cone duality and pointedness. Every scalar EA state is affine in this finite-dimensional interval, since additivity gives rational homogeneity and monotonicity squeezes irrational scalars; it therefore corresponds to a normalized positive functional on $V$. By equality of full sharp restrictions the displayed relation holds exactly for the transported labels $h(a_i)$ in $W$. This constructs the unique linear isomorphism extending $h$. As $E$ and $F$ are their respective sharp convex hulls, the linear isomorphism sends one interval onto the other, preserving and reflecting its partial addition and complement. Equivalently the coinciding state inequalities identify the entire two positive cones.
\end{proof}
In fact the full-state hypothesis may be replaced by preservation and reflection of all real linear relations among the sharp labels. The uniqueness of a linear map and equality of the sharp convex hulls still give the conclusion. The full-state restrictions guarantee exactly that missing linear information.

\begin{proposition}
The abstract partial sharp structure alone does not determine a finite-dimensional closed order-unit interval, even in dimension three.
\end{proposition}
\begin{proof}
For either norm $\|\cdot\|_2$ or $\|\cdot\|_\infty$ on $\mathbb R^2$, set $V=\mathbb R\oplus\mathbb R^2$ with cone $C=\{(t,x):t\ge\|x\|\}$ and unit $u=(1,0)$. The interval is
\[
E=\{(t,x):0\le t\le1,\ \|x\|\le\min(t,1-t)\}.
\]
Besides the endpoints, a sharp element must have both itself and its complement on the cone boundary: if one is interior and the other nonzero, a sufficiently small positive multiple of the latter gives a nonzero common lower bound. Both are boundary exactly when $t=1/2$, $\|x\|=1/2$. Conversely for such an element any common lower bound $(s,y)\ge0$ obeys $\|x-y\|\le1/2-s$, $\|-x-y\|\le1/2-s$. The triangle inequality gives $1=2\|x\|\le1-2s$; hence $s=0$ and $y=0$. Thus the nontrivial sharps in both norm models are precisely the sphere at height $1/2$. A sum of two such elements is an effect iff their vector components are opposite, since the time-coordinate of the sum is $1$. Both sharp partial structures are therefore continuum many complementary pairs and the shared endpoints (isomorphic to the corresponding horizontal sum).

Every effect is in the convex hull of the central cross-section $\{1/2\}\times\{x:\|x\|\le1/2\}$ and the two endpoints. At height $1/2$ a cross-section point is extreme in the entire interval precisely if its vector component is an extreme point of that norm ball: a supporting functional of norm one takes maximal value $1/2$ only on the same height cross-section, so a decomposition of such a boundary extreme point must remain there. The Euclidean disk has continuum many extreme points; the square has four. Including the two endpoints, the intervals have different cardinalities of extreme points and are not affinely isomorphic. They are not even isomorphic as unexpanded EAs: a unital additive bijection and its inverse preserve order and rational homogeneity, hence by the order squeeze also real homogeneity and affine combinations. Such a bijection would be an affine isomorphism, contradiction.
\end{proof}
These elementary convex-geometric facts are included to clarify the boundary of reconstruction, not as claims of a novel theorem on norm cones. The counterexample deliberately uses only abstract sharp sums, not matched full-state restrictions. The remaining research problem is which extra relations on the sharp labels force their real linear dependencies and hence recover the order interval.
\subsection{Point separation without order reflection}
The gap between point separation and order reflection for a chosen state family is real even in the smallest model families. Take the six-element OMP $MO_2$ with two complementary pairs $p,p'$ and $q,q'$. Define a morphism to the ordinary effect algebra $[0,1]^2$ by
\[
p\mapsto(0.3,0.7),\quad p'\mapsto(0.7,0.3),\qquad
q\mapsto(0.4,0.8),\quad q'\mapsto(0.6,0.2)
\]
and send $0,1$ to the constant vectors. All labels are distinct, complements and required sums are preserved. The coordinate states separate the image, but the image of $p$ is below that of $q$ while $p\not\le q$ in $MO_2$. Thus injectivity plus these chosen point-separating states does not imply order reflection. The full scalar state space of $MO_2$ itself does determine order, as its four binary characters show; this is not a counterexample for the full state family. This simple example also rules out assuming that all injective effect morphisms preserve sharpness: here nontrivial projection-like sharp source elements become unsharp positive vectors.

\subsection{Full state separation without order determination: an explicit finite OMP}
The following independently audited internal result FRT023 \cite{FRT023} is stronger than the chosen-state example. Let $J=\{-16,\ldots,-1,1,\ldots,16\}$, with atoms $a_j$, coatoms $A_j=a_j'$, and bounds $0,1$. Use the following 31 unordered triples:
\[
\begin{array}{rrr|rrr|rrr}
-13&3&10&-15&1&14&-10&-4&14\\
-9&4&5&-13&-1&14&-14&2&12\\
-14&5&9&-6&-5&11&-15&2&13\\
-15&6&9&-7&-1&8&-10&3&7\\
-10&-5&15&-11&3&8&-9&-3&12\\
-12&-1&13&-4&-2&6&-6&-2&8\\
-9&-4&13&-5&-1&6&-5&1&4\\
-14&3&11&-12&-3&15&-11&-5&16\\
-6&-3&9&-8&-7&15&-16&7&9\\
-11&-3&14&-9&-7&16&-8&-2&10\\
-8&1&7&&&&&&
\end{array}
\]
In the graph obtained by joining pairs from each triple, impose $a_i\le A_j$ exactly for graph edges besides bound and reflexive relations. The graph has no loops, every vertex belongs to a triple, each edge is in exactly one triple, and its endpoints share exactly the third vertex as their common neighbor (these finite conditions are checked by enumerating the 93 edges from the displayed triples and intersecting the neighbor sets). Consequently a nonzero orthogonal atom pair joins to the coatom of the third vertex, an atom and its complementary coatom join to $1$, and all other nontrivial comparable cases of the orthomodular law follow by the same triple decomposition. These facts define an OMP of 66 elements.

Let $D$ be the 31 by 32 incidence matrix of these triples, with columns in increasing integer order. Every triple sums to zero in its integer labels, so the vector $(j)_{j\in J}$ is in its kernel. The determinant of the first 31 columns of $D$ is $48$ by exact integer elimination (the primary report's accompanying reproducibility certificate checks this, as well as the graph facts). Thus the kernel is exactly one-dimensional. The state equations are $D(s(a_j))_j=\boldsymbol{1}$ and $s(A_j)=1-s(a_j)$, hence all scalar states are
\[
s(a_j)=1/3+jt,\qquad s(A_j)=2/3-jt,\qquad |t|\le1/48.
\]
The extreme slopes $\pm16$ impose the bounds on $t$, and these bounds suffice for all labels. Two different affine coordinate functions are separated at at least one of the two endpoints, and all 66 event labels have distinct affine functions. Thus the endpoint states separate the entire finite OMP. But $a_1\nleq A_2$ because the edge $\{1,2\}$ is absent, and every state satisfies
\[
s(a_1)+s(a_2)=2/3+3t\le 35/48<1,
\]
so $s(a_1)<s(A_2)$ for every state. This is a counterexample to full-state order determination. It has a faithful locally additive effect model via the two endpoint states (diagonal matrices), but no strong effect embedding, by the equivalence between order determination and strong embedding proved earlier. In fact every effect assignment on any Hilbert space has the same operator-affine expression $I/3+jT$, with $-I/48\le T\le I/48$ and atomic effects at most $2I/3$; if all atom images were projections they would be zero, contradicting a block sum. Thus no sharp representation exists even without injectivity. This is a private theorem and exact certificate supplied for independent author review, not yet a public primary publication; public use requires a verifiable proof and authorization to release its supporting materials.

\section{Probability: effect-valued observables and statistical duals}
A finite observable is a normalized EA morphism from a finite Boolean algebra, equivalently a finite summable outcome family with total $1$. In a countable or measurable setting the observable preserves the stipulated countable disjoint sums, and composition with a countably additive state gives a probability measure \cite[Thm.\ 1]{EA-Dposets}. The abstract existence of the state and the realization of all its observable distributions are separate questions.

For monotone $\sigma$-complete RDP or MV classes, the Loomis--Sikorski representation yields function tribes and measurable lifts. Dvure\v censkij \cite[Thm.\ 4.8]{EA-TribeStates} obtains integral representation for $\sigma$-additive states on $\sigma$-MV algebras by lifting to tribes. The general compact-convex state representation in Thm.\ 6.1 identifies elements with equal state evaluations and does not entail injectivity of a pointwise representation. Pulmannová--Vinceková \cite[Thm.\ 3.3]{EA-Tribes} require additional conditions on the representing tribe for an MV conclusion. Observables in \cite{EA-Smearing,EA-SmearSpectral} are represented by smearing a sharp or basic observable via suitable kernels, under specified block, RDP and completeness assumptions. In operator quantum theory the analogous physical operation is classical postprocessing of the measured outcomes, so smearing is not arbitrary state-space averaging.

In RDP EAs refinability permits entropy of finite partitions to be compared after common refinement. Di Nola et al.\ \cite[Thm.\ 4.1]{EA-EntropyI} establish an asymptotic entropy limit under the stated dynamical assumptions via subadditivity. Their MV specialization \cite[Thm.\ 11.3]{EA-EntropyII} uses Loomis--Sikorski lifting of measurable partitions to compare entropy. These are state- and dynamics-dependent classical/operational partition invariants, not a derivation of von Neumann entropy in an arbitrary EA.

The observable-existence property asks whether a spectral resolution determines an observable. Dvure\v censkij \cite[Thms.\ 3.3,4.9]{EA-Observables} proves it in representable monotone $\sigma$-complete settings and in the stated OA/interpolation case. The multidimensional versions \cite[Thms.\ 5.1,5.2,5.6,5.7]{EA-SpectralLift} lift spectral values to tribes, prove positivity of rectangle increments and invoke measure extension. Arbitrary noncommuting collections of marginal observables need not possess a joint spectral resolution. The Olson order \cite[Thms.\ 3.6--3.7]{EA-Olson} obtains lattice completeness of bounded observables via spectral thresholds; the MV sum \cite[Thm.\ 4.4]{EA-SumObservable} is a separate lattice-ordered semigroup operation, not the usual sum of noncommuting quantum observables.

Effect monoids add a sequential-like total multiplicative structure that distributes over permitted sums and has unit. The complete structure theorem \cite[Thms.\ 68--69]{EA-MonoidStructure} embeds omega-complete monoids into a product of a Boolean algebra and continuous functions on a basically disconnected compact Hausdorff space; directed completeness yields an isomorphism with stronger topological condition. Corollary 70 proves commutativity in the omega-complete case. This theorem is about the probability scalars of effectus-style models rather than every abstract EA. It contrasts with the noncommutative sequential product of quantum effects, which lacks all monoid axioms of this type.

\section{Measurement: compatibility and joint refinement}\label{sec:measurement}
For two finite POVMs $(A_i)$ and $(B_j)$ a joint measurement is a positive family $(G_{ij})$ with prescribed marginals. For one sharp marginal, $0\le G_{ij}\le A_i$ implies $G_{ij}=A_iG_{ij}A_i$, so each $B_j$ commutes with all $A_i$. Conversely if they commute, $G_{ij}=A_iB_j$ is the unique joint family. This operator proof underlies the stronger sharp-observable conclusions of \cite[Prop.\ 8]{EA-HRS}. For two binary effects $A,B$, the exact criterion is
\[
0\le C\le A,B,\qquad A+B-C\le I.
\]
Indeed the four joint entries are $C,A-C,B-C,I-A-B+C$. Conversely all four nonnegative entries of any joint observable necessarily have these forms. Stano--Reitzner--Heinosaari \cite[Prop.\ 1, Thm.\ 1]{EA-Qubit} derive the biased-qubit coexistence geometry, and Yu et al.\ \cite[Thm.\ 1]{EA-YuBinary} obtain the corresponding exact single-inequality criterion.

For unbiased binary qubit effects $A=(I+a\cdot\sigma)/2$, $B=(I+b\cdot\sigma)/2$, the condition simplifies to
\[
\|a+b\|+\|a-b\|\le2.
\]
For necessity write four positive joint effects as $(c_{\epsilon\eta}I+v_{\epsilon\eta}\cdot\sigma)/4$, where $c_{\epsilon\eta}\ge\|v_{\epsilon\eta}\|$, $\sum c_{\epsilon\eta}=4$. Marginals give $v_{++}-v_{--}=2(a+b)$ and $v_{+-}-v_{-+}=2(a-b)$. Triangle inequality gives the result. Conversely choose $\lambda\in[\|a+b\|,2-\|a-b\|]$ and take
\[
G_{\epsilon\eta}=\tfrac14[(1+\epsilon\eta(\lambda-1))I+
(\epsilon a+\eta b)\cdot\sigma].
\]
All four are positive and the marginals are correct. Orthogonal directions with equal length $\eta$ are pairwise joint for $\eta\le1/\sqrt2$. For three orthogonal directions the criterion is $\eta\le1/\sqrt3$ \cite[Prop.\ 2]{EA-HRS}; the three-direction octant family proves sufficiency, while positivity and the marginal vectors imply the necessary bound by summing dot products with the signed unit-direction triples. Hence $\eta$ strictly between these thresholds gives a triple whose pairs are joint but which is not joint.

\subsection{Coexistence versus joint measurability}
Coexistence of outcome effects means inclusion in the range of a mother observable. This does not require disjoint coarse-graining partitions realizing each whole measurement jointly. Reeb--Reitzner--Wolf \cite[Prop.\ 1]{EA-CoexistNot} give three-outcome and binary counterexamples in operator effects; rank-one support and positivity force incompatible partitions. Haapasalo--Pellonpää--Uola \cite[Thms.\ 1--2]{EA-Extreme} show further distinctions involving binarizations and extreme discrete observables: extremality can force coherent relabeling via the dilation construction. Kunjwal--Heunen--Fritz \cite{EA-Kunjwal} realize arbitrary finite joint-measurability hypergraphs by operator POVMs, using Clifford-generator unsharpness thresholds and direct sums. Andrejic--Kunjwal \cite[Thms.\ 7--8]{EA-Andrejic} specialize to qubit structures through marginal surgery and explicit constructions. The realizability of a compatibility hypergraph is not a faithful realization of an arbitrary effect algebra with named equalities and nonorders.

\subsection{Möbius witnesses for arbitrary finite subsets}
For an interval EA in an ordered abelian group and a finite set $S$ of effects, Jen\v ca \cite[Thm.\ 3]{EA-Witness} gives the exact criterion of a witness map $\beta$ on the finite subsets, $\beta(\varnothing)=1$ and $\beta(\{a\})=a$, satisfying
\[
D_\beta(X,A)=\sum_{X\subseteq Z\subseteq A}(-1)^{|X|+|Z|}\beta(Z)\ge0
\]
for all $X\subseteq A\subseteq S$. The differences are computed in the ambient group, not by unrestricted sums in the EA. For finite $A$ the values $D_\beta(X,A)$ give a Boolean atom assignment, whose total is 1 and whose sum on all atoms containing $a$ is $a$ by Möbius inversion. Adding $c$ splits $D_\beta(X,A)$ into the two nonnegative descendants $D_\beta(X,A\cup\{c\})$ and $D_\beta(X\cup\{c\},A\cup\{c\})$; this ensures consistent coordinate embeddings. The converse uses intersection weights in a mother Boolean observable. For infinite $S$ the compatible finite Boolean diagram yields a directed construction. This is a global witness theorem, not simply a pairwise test. The extension theorem \cite[Thm.\ 3]{EA-WitnessExt} describes precisely when an existing witness can extend through one more effect by a new map satisfying Möbius inequalities. For general EAs without a group, compatibility support mappings \cite[Thms.\ 1--2]{EA-Support} replace inclusion-exclusion with appropriate partial differences and Boolean refinement. They impose enough structure to form the global observable without assuming a group interval.

\subsection{A finite witness calculation and the role of compatibility}
To illustrate the witness theorem without using an ambient operation illegitimately, take $S=\{A,B\}$ in the operator interval. Set $\beta(\varnothing)=I$, $\beta(\{A\})=A$, $\beta(\{B\})=B$. An unknown $C=\beta(\{A,B\})$ gives the four coefficients
\[
C,\quad A-C,\quad B-C,\quad I-A-B+C.
\]
The witness positivity conditions are precisely the binary joint POVM conditions derived earlier. In particular there is no theorem that $\beta(\{A,B\})$ must equal the product $AB$: when $A,B$ fail to commute $AB$ need not even be self-adjoint, yet there may be a positive witness. For three labels a new common coefficient $D=\beta(\{A,B,C\})$ must satisfy all eight signed inclusion--exclusion inequalities. For instance with pair values $C_{AB}$, $C_{AC}$, $C_{BC}$ the coefficient with just $A$ true is $A-C_{AB}-C_{AC}+D$ and the coefficient with all three false is
\[
I-A-B-C+C_{AB}+C_{AC}+C_{BC}-D.
\]
Pairwise compatibility controls positivity of four-way marginals separately, but does not establish existence of one $D$ making all eight positive. The three orthogonal qubit counterexample exhibits this exact failure. The nonlinear issue for arbitrary abstract EA is that the indicated subtraction expression itself might be undefined unless the witness has first been encoded in the correct ordered group. The general compatibility-support mapping theorem addresses this, not by assuming a formal ring structure but by replacing subtraction with admissible partial difference identities.

For commuting positive operator effects, one possible witness is $\beta(X)=\prod_{A\in X}A$. Since they commute, simultaneous functional calculus identifies
\[
D_\beta(X,S)=\prod_{A\in X}A\prod_{B\in S\setminus X}(I-B)\ge0.
\]
Thus joint binary compatibility follows directly without solving an SDP. It is important not to extend the displayed proof to noncommuting operators by choosing an arbitrary order of multiplication; such a product is not necessarily an effect, and the factorization of Möbius coefficients ceases to imply positivity.

\subsection{A sufficient tree coupling under a classical conditional law}
A useful positive gluing case can be proved in full. Suppose data at the vertices of a finite tree are consistent probability distributions on finite tuples of classical variables. Let the variables have the running-intersection property (the vertices containing any given variable form a connected subtree). Root the tree. On attaching a child tuple, its overlap with all variables already attached equals its intersection with its parent. Let $X$ be an assignment to old variables, $Y$ an assignment to new variables, and $Z$ their overlap value. Let $p(X)$ be the assembled distribution, $q(Y,Z)$ the child distribution and $r(Z)$ their common marginal. Define
\[
p'(X,Y)=
\begin{cases}
p(X)q(Y,Z)/r(Z),&r(Z)>0,\\
0,&r(Z)=0.
\end{cases}
\]
All entries are nonnegative, and a zero marginal implies the corresponding nonnegative rows vanish, so both old and new marginals are preserved. Summation gives normalization. Induction along the tree yields a full joint family. This proof also applies coordinatewise to pairwise commuting effects under an appropriate joint functional calculus: bounded nonnegative measurable conditional ratios (defined as zero on the zero-mass set) yield positive operators in the commutative von Neumann algebra. The ratio involves an actual common compatible probability representation, not merely pairwise state equality. In general operator effects the products and inverse of a common marginal are not a positive conditional law. The fixed common-summand normalization gives an interval isomorphism but does not provide an operator analogue of conditional independence. Thus the classical proof pinpoints the missing noncommutative operation rather than asserting tree gluing on local overlap equality alone.

\subsection{A fixed common summand}
Consider two finite positive partitions $(A_i)$ and $(B_j)$ with the same total bounded positive operator $S$ on a Hilbert space $H$. The case $S=0$ is trivial. Write $H_S=\overline{\operatorname{ran}S^{1/2}}$. For each $0\le A\le S$ define a sesquilinear form on the dense subspace $\operatorname{ran}S^{1/2}$ of $H_S$ by
\[
q(S^{1/2}x,S^{1/2}y)=\langle x,Ay\rangle .
\]
The positive form associated with $A$ satisfies Cauchy--Schwarz. Since $A\le S$, its absolute value is at most $\|S^{1/2}x\|\,\|S^{1/2}y\|$. Hence the definition is independent of the preimages, and the form extends to a unique bounded positive form on $H_S$ with diagonal bounded above by the squared norm. Its representing operator $\widehat A$ satisfies $0\le\widehat A\le I_{H_S}$ and
\[
A=S^{1/2}\widehat A S^{1/2},
\]
where $\widehat A$ is extended by zero off $H_S$. Conversely this congruence sends every effect on $H_S$ to a positive operator dominated by $S$. Density of the range of $S^{1/2}$ proves injectivity. The correspondence is additive on the specified finite positive partitions, since equality of their congruences implies equality of their normalized sums. Thus the normalized families $(\widehat A_i)$ and $(\widehat B_j)$ are POVMs and a common refinement of the original partitions exists iff the normalized POVMs are jointly measurable. No inverse of $S$ is required, even when its range is not closed.

If one normalized partition is sharp, joint refinement is possible exactly when each of its projections commutes with every effect of the other normalized partition. The unique cell is obtained by multiplying the normalized effects and applying the congruence. This extends the sharp POVM criterion to a fixed common summand in arbitrary Hilbert dimension.

If all local effects in a finite diagram commute pairwise, they can be simultaneously diagonalized in finite dimension, reducing positive refinements to classical marginal distributions at each coordinate. For tree-shaped consistent diagrams of finite classical measurements, the join-tree result gives a global joint family coordinate by coordinate. The unsharp noncommuting case is the core difficulty.
\subsection{Separation of infeasible refinements}
For a fixed finite-dimensional matrix refinement, identify the linear marginal map $L$ of all cells to all row and column effects. The feasible cone of marginals with a prescribed common total is closed: for a convergent sequence of feasible marginal data, all corresponding cell norms are bounded by the norms of the common totals, hence a subsequence of the finitely many cells converges to positive cells realizing the limit. Therefore an infeasible fixed marginal point is separated by a real linear functional from the closed feasible cone (or from its appropriate affine section). This is an exact dual certificate, not just numerical optimizer failure. A dimension-independent list of such certificates is a different research goal, since the number of real variables grows quadratically with dimension and the feasible cones change.

\subsection{Exact effect shadows and graph interfaces}
In \cite[Thm.~8.1]{H8}, a finite connected simple cubic bipartite graph of girth $g$ has the additional property that every edge cut of size less than $g$ has a forest shore. In the edge-diagram setting (i) any bounded subortholattice on at most $k$ generators, for sufficiently large $g$, lies in a full Hilbert-representable forest sublattice $F$ with exactly the same restrictions of positive-operator state sets on those generators, for every real or complex $H$. The forest is independent of the state and $H$. (ii) After deleting a fixed number $r$ of disjoint edges and introducing separate boundary labels, sufficiently large girth and endpoint separation imply that prescribed terminal effects extend to all rows exactly when the sum of effects on one shore equals the sum on the opposite shore.
These are exact extensions of positive operator assignments under graph and separation conditions. They do not necessarily produce injective sharp projection representations, arbitrary OMP effect extensions, or global refinements of arbitrary jointly measurable POVMs. For prospective research, the proof's scalar flows, mass balance and positive buffer provide an explicit construction to try on wider interface families.
Higuchi's Theorem 8.1 \cite{H8} is unusually constructive because its operator state restrictions are equal as sets, not merely bounded moments or numerical estimates. In its cubic bipartite family the equality of shore totals is an exact feasibility invariant. The proof uses finite graph cut inequalities, scalar flow corrections and buffer estimates to transport positive operator assignments. A future effect-envelope theorem should identify the invariant replacing the shore total for broader graphs and general local effects. If it claims the result for sharp projection assignments as well, additional operator constraints are mandatory. Tree gluing of marked operator algebras in Sections 17--18 of the same preprint fixes an entire local $C^*$-representation structure; this is distinct from matching positive-operator states.

\subsection{Dimension and context deletion}
A recent internal result (FRT011; independently checked, unpublished here, \cite{FRT011}) constructs families indexed by $d=3m$, integers $q\ge2$ and deletion cost $k$ with minimum effect realization dimension $d$ and minimum sharp realization dimension $qd$. The finite preparation family is fixed at each $d$, independent of the other two parameters. The strict deterministic context deletion count is $k$, while for probability reproduction the classical deletion cost is bounded between $k$ and $40k$. The realization in that report is injective on the retained labels and preserves prescribed context sums, complements and listed preparation probabilities. It is not assumed to reflect every ambient order, compatibility or sum domain. Context deletion retains the labels and complements (uncovered labels form four-element Boolean contexts). Thus it is not the exact strong embedding notion in the earlier theorem.

There is also an elementary bound for any fixed finite set of separating preparation probabilities. Suppose $m$ normalized probability assignments $s_1,\ldots,s_m$ are given, each additive on the prescribed contexts, and together distinguish the labels. The diagonal effect
\[
D_a=\operatorname{diag}(s_1(a),\ldots,s_m(a))\in E(\mathbb C^m)
\]
preserves all required sums and complements, and is injective by the separation assumption. The state represented by the $i$th standard basis vector yields exactly the given $s_i$ on every label. Thus the minimum weak effect dimension is at most $m$; one cannot produce unbounded such dimensions with a single constant-size separating list. If the numerical probabilities are non-deterministic, forcing them to arise from sharp projections and specified physical preparation constraints changes the problem. In particular replacing a diagonal value strictly between zero and one by a projection while preserving other operator-algebra data is not simply a classical coordinate change. The proof of the dimension bound explains why the quantifier on the fixed preparation list is mathematically necessary.

The scope and quantifiers matter: the preparation list is not one fixed finite list for unbounded $d$. These results show simultaneously that replacing a required sharp effect by a general effect may change optimal dimension arbitrarily, and that deleting contexts is not the same procedure as replacing operator effects by scalar state assignments. They do not contradict finite bare EA recognition by LP, because they include specified realization and probability constraints. FRT011 remains a private source pending author approval and publication; no priority assertion is made.

\section{Composition and tensor products}\label{sec:composition}
A bimorphism $E\times F\to G$ preserves sums separately and sends $(1,1)$ to $1$. A tensor represents such maps. Gudder--Greechie \cite[Thm.\ 4]{EA-Counter} construct an incompatible nondegenerate case using repeated additions forcing inconsistent multiples. Modern conventions permit the degenerate one-element algebra, and Lachman \cite[Thms.\ 3.3,3.5]{EA-Lachman} derives adjointness to a suitable morphism interval, preservation of connected colimits and a universal group tensor correspondence. Corollary 5.3 shows RDP need not survive tensoring. This reconciles rather than contradicts the older obstruction: a universal object collapsed to $0=1$ is not a physical nondegenerate composite. The presheaf Day-convolution comparison \cite[Thms.\ 4--5]{EA-Presheaf} provides another categorical description with the relevant subcategory and reflection.

For cone intervals there is also a minimal versus maximal tensor cone: the minimal cone is generated by positive simple tensors, while the maximal cone tests positivity against all products of positive functionals. They agree in suitable classical situations but differ for quantum systems. On two complex qubits the entangled rank-one density matrix of $(e_1\otimes e_1+e_2\otimes e_2)/\sqrt2$ is not a convex mixture of positive product densities. Indeed a positive summand dominated by a rank-one matrix has support in that one-dimensional entangled line, which contains no nonzero product vector. This is an explicit obstruction to identifying the abstract convex tensor with all operator state tensors by simple products. The notion of physical composite also retains matrix positivity, and the operator tensor is not specified by the scalar-state space alone. A local refinement is not an automatic tensor of measurement contexts; all matching marginals must be respected.

\subsection{Finite tensor tests and loss of state information}
The existence of a bimorphism requires mutual consistency of both local sum tables. Even a scalar-valued bimorphism need not be a product of two normalized states. On two classical two-point spaces, a joint probability distribution is a bimorphism of the Boolean event algebras into $[0,1]$, with the two local marginals obtained by inserting the unit in the other argument. Take the diagonal distribution $P(0,0)=P(1,1)=1/2$ and the uniform product distribution $Q(i,j)=1/4$. Both have the same marginals, but their cross-event values differ. Therefore the local state pair alone does not determine a state on the composite. On a physical tensor of quantum systems this freedom is enlarged by entanglement and by the operator order.

The universal group of an EA records integer linear relations among coarse-grained events; its tensor correspondence does not capture every positive composite-extension question. In the marked operator interval setting a product state is bilinear positive on simple positive tensors, and the maximal cone is constrained by the choices of such tests. To see the difference at matrix level already, consider the swap $F$ on $\mathbb C^2\otimes\mathbb C^2$: for product vectors $x\otimes y$, its expectation is $|\langle x,y\rangle|^2\ge0$. Hence every positive product density gives a nonnegative pairing with $F$ by decomposing both positive factors into rank-one densities. Yet $F$ has a negative eigenvalue on the antisymmetric subspace. The product-test cone therefore contains Hermitian operators not positive in the physical operator order. This is independent of the rank-one entangled-state argument and demonstrates both sides of the order problem: entangled effects or states outside product mixtures and operators invisible to product positivity tests. A claim of matrix-order faithfulness must explicitly control such tests.

A universal algebraic product could still be useful if it came equipped with a faithful representation preserving the local cones at every matrix size. The earlier counterexamples do not refute that goal for selected families. The necessary condition is that all local positive relations have globally consistent extensions, and that no new relation between old elements is imposed by the tensor quotient. In an abstract partial algebra the relevant forbidden domains must also be checked. The strong finite EA embedding criterion handles unmarked finite tables but not this decorated problem; the two-point scalar example already shows that marginal state uniqueness is the wrong criterion.

\section{Quantum information: steering, incompatibility and resource measures}
For finite POVMs $(A_{a|x})$ on a system of dimension $d$, consider the maximally entangled state $\Phi=d^{-1/2}\sum_i e_i\otimes e_i$. Bob's assemblage is $\sigma_{a|x}=A_{a|x}^{T}/d$. If the POVMs have a common parent $G_\lambda$ with stochastic response probabilities $p(a|x,\lambda)$, then $\sigma_{a|x}=\sum_\lambda p(a|x,\lambda)G_\lambda^T/d$ is a local hidden-state assemblage. Conversely from $\sigma_{a|x}=\sum_\lambda p(a|x,\lambda)\tau_\lambda$, $\sum_\lambda\tau_\lambda=I/d$, the effects $G_\lambda=d\tau_\lambda^T$ form a common parent. Thus joint measurability is exactly the failure of steering with this specified state; with any other bipartite state a joint mother still supplies a hidden-state model. This is the central bridge of \cite[Observation 1]{EA-Steering2014}. The general assemblage-to-measurement correspondence \cite{EA-SteeringMapping} replaces $d$ with the congruence by the inverse square root of the reduced state on its support. This requires a specified physical operator model; the bare EA tensor need not provide it.

Robustness quantifies the amount of added noise needed for joint measurability. For a fixed dimension and specified noise prescription, choose a positive parent POVM for the noisy marginals and maximize retained signal parameter. This is a semidefinite optimization with dual witness; Designolle et al.\ \cite[Eq.\ 23]{EA-Robustness} compare distinct noise prescriptions and prove dual equality for their models via strict feasibility. Cavalcanti--Skrzypczyk \cite[Eqs.\ 25--32]{EA-QuantSteering} derive inequalities connecting incompatibility to steering and nonlocality robustness under matching noise schemes. A scalar robust value cannot be transferred to a different noise model without proof. Heinosaari et al.\ \cite[Props.\ 3--4]{EA-BreakChannels} show depolarization at $t\le1/n$ breaks incompatibility of any $n$ measurements by randomly selecting one of the $n$ outcome devices and simulating the others; such channels form convex ideals under concatenation. Their other work \cite{EA-Devices} distinguishes compatibility of instruments, channels and operations from compatibility of effects as observables.

The incompatibility in subspaces study \cite{EA-Compression} constructs finite-dimensional measurements for which compression to all strict subspaces loses incompatibility, as well as other compression behaviors. This matters for dimension-reduction arguments: failure to find an obstruction in compressed models does not show all dimensions compatible. The moment hierarchy \cite{EA-NPA} replaces the infinite operator problem with finite positive semidefinite matrices of words; a consistent hierarchy provides a commuting-operator realization by GNS. It does not give a finite-dimensional matrix dimension bound or a general spatial realization. Thus moment witnesses, dimension tests, exact compatibility and strong representation require distinct certificates.

\section{Research agenda: scalar order, operator structure and faithful extension}
The most promising questions for general effect algebra theory concern preservation of data beyond ordinary finite effect embeddability, which is already settled by the order-determining state theorem. This section addresses four precisely delimited targets.
\begin{problem}[Uniform local state-order witnesses]
For specified infinite families of finite compatible-context diagrams, find structural local conditions that ensure an order-determining global state family; alternatively prove lower bounds on the radius or amount of local state data needed.
\end{problem}
A chosen point-separating state family is not sufficient even for $MO_2$ (whose full state space does determine order). The 66-element example in Section 16 separates these properties for the entire scalar state family. Matching a state on each compatible chart is weaker still. The finite LP decides a single diagram but says little about uniform local tests. A proof must provide, for every ordered pair $a\nleq b$, a global positive normalized state with $s(a)>s(b)$, or construct a family defeating the proposed uniform test. A linear rank argument detecting only nonzero differences is inadequate. This is a genuine order-reflection issue.

One relevant internal advance, FRT022 \cite{FRT022} (unpublished, independent check completed), studies finite weak closures $W$ of projection-valued measurements in a fixed real or complex finite-dimensional Hilbert model. The closure includes complements and sums of physically orthogonal projections but not arbitrary lattice joins. When all two-valued states (not the full scalar state family) extend to linear functionals on the real span $V$ and these functionals separate $V$, choosing a dual basis gives both $|W|,|S_2(W)|\le 2^{\dim V}$. This does not imply reflection of event order by the deterministic states: a dimension-17 three-PVM example has all fourteen deterministic states as physical pure-state restrictions spanning the dual, but misses a nonorder with negative eigenvalue $-1/3$. A dimension-14 KCBS example reflects all event orders but misses positivity on the real span, with a negative operator expectation $2-\sqrt5$. Thus finite linear faithfulness, order reflection on event labels and cone positivity reflection are distinct. The exact atom Gram criterion can be stated directly. If $\mathcal A$ is the atom set of such a finite physical weak closure and $S_2$ its two-valued states, write
\[
G_{ab}=\operatorname{Tr}(ab),\qquad C_{ab}=\sum_{s\in S_2}s(a)s(b).
\]
Then the generalized two-valued order-reflection condition is equivalent to $\operatorname{supp}G=\operatorname{supp}C$. Indeed $a\perp b$ forces simultaneous truth impossible, whereas if $ab\ne0$ and order is reflected there is a state witnessing $a\nleq I-b$, with both atoms true. Conversely if $p\nleq q$, write $p,I-q$ as orthosums of atoms (finite weak closure ensures an atomic decomposition by subtraction); $\operatorname{Tr}(p(I-q))$ is a positive sum of nonnegative atom overlaps, so one pair has simultaneous truth and witnesses $s(p)=1,s(q)=0$. In the finite case the optimal coefficient in a bound $G_{ab}\le c C_{ab}$ is the maximum of ratios over positive entries. This proof uses the physical trace identity and the full atom structure and is not a generic property of arbitrary EAs. Hence the criterion applies to finite physical weak closures; the original specified correlated-angle family remains open. This directly motivates a stronger state-extension invariant rather than enlarging an arbitrary finite list of inequalities.

\begin{problem}[Positive refinement on trees]
For a finite tree cover of prescribed POVM tuples with joint refinements at vertices and consistently identified overlap POVMs, characterize existence of a global joint family preserving every prescribed local joint marginal, by an operator-order criterion uniform in Hilbert dimension.
\end{problem}
The fixed summand normalization and separation arguments below identify two exact special tools. The tree case of commuting data is classical; any proposed induction must transport feasible boundary families rather than just one chosen witness. Noncommuting constraints at a branch can obstruct compatibility even when scalar couplings exist. At fixed matrix size ordinary positive marginal constraints form an SDP. A meaningful general result would describe the operator boundary sets that compose under arbitrary leaf elimination without assuming fixed matrix size or commutativity. A failed finite-size SDP supplies a witness for one model, not a general obstruction. Higuchi's graph gluing constructions in \cite{H8} supply concrete balance and positivity mechanisms for selected interfaces.

\begin{problem}[Intrinsic relations and linear sharp reconstruction]
For finite-dimensional closed pointed generating order-unit cones, identify natural intrinsic additional relations on the abstract sharp partial structure that characterize its real linear dependencies. In particular, in a specified spectral subclass, can the relations recording transition probabilities between sharp contexts, without assuming full state restrictions or an a priori linear identification, force affine interval reconstruction?
\end{problem}
The earlier formulation seeking examples with positive codimension of the intrinsic sharp span is impossible, as proved in the states chapter. The full set of scalar state restrictions already detects all linear dependencies and is sufficient; neither is an open problem. On the other hand the norm-cone example proves that bare sharp sums are insufficient, even for three-dimensional intervals. The genuine residual question must specify an intermediate invariant that is stronger than sharp disjoint sums but weaker than the entire dual state space. One candidate is a distinguished transition-state assignment on sharp outcomes under stipulated spectral-context axioms; one must establish that its evaluation relations detect all real dependencies (or exhibit two cones with identical prescribed transition data and different dependencies). Merely matching a finite chosen list of sharp effects does not meet this requirement, since the entire intrinsic sharp set and its designated relation are part of the input. A successful result would determine precisely which statistical or intrinsic data are sufficient, rather than negate compact convex geometry.

\begin{problem}[Matrix order and dimension of marked intervals]
For families of finite sharp diagrams, determine when the scalar order interval generated by state constraints admits an operator system realization with prescribed sharp labels, partial sums and their reflected domains. Determine minimal dimension bounds when prescribed states or transition data must also be preserved.
\end{problem}
At scalar level the cone is defined by exactly the normalized positive states. At matrix level a compatible sequence of positive cones must exist and the designated sharps must become projections when required. A proof must show that every forbidden order still has a separating positive witness and that imposing multiplication or matrix positivity creates no unintended label identification. Scalar evaluation does not suffice. The transpose example shows why preserving scalar order alone does not recover a specified operator system.

An internal result FRT024 \cite{FRT024} (unpublished) provides an exact classification for a narrow model of graph gluing: each edge carries a marked two-generator $M_2(\mathbb C)$ chart with two prescribed self-adjoint symmetries having fixed real anticommutator parameter $g_{ij}\in(-1,1)$. The sharp chart gluing test is equivalent to existence of a positive semidefinite completion of the partial Gram matrix with diagonal 1 and edge entries $g_{ij}$: necessity is positivity of squares of real linear combinations of common symmetries in any state, and sufficiency follows by a Clifford representation of real Gram vectors. For completeness, the complete-order version is distinct. For each selected edge $e=\{u,v\}$ let $R^e$ be an independent real symmetric matrix indexed by vertices, with constraints
\[
\begin{gathered}
R^e\succeq0,\quad R^e_{ii}\le1,\quad R^e_{uu}=R^e_{vv}=1,\\
\begin{pmatrix}
1-R^e_{ii}&g_{ij}-R^e_{ij}\\
g_{ij}-R^e_{ij}&1-R^e_{jj}
\end{pmatrix}\succeq0 \quad(ij\text{ an edge}).
\end{gathered}
\]
The local operator systems are the real marked symmetry planes (with their complex operator-system spans and inherited matrix orders). The theorem states that a common family of unital complete-order embeddings exists iff these constraints are feasible for every edge. The shared images of vertex marks in this complete-order problem are self-adjoint contractions, not necessarily projections or symmetries. For necessity use the UCP inverse on the selected edge image and extend it to the common operator carrier by Arveson extension. Apply the resulting UCP maps to every marked symmetry, take the real Gram matrix of the resulting contractions in a normalized state of $M_2$, and use the Schwarz inequality on $\alpha x_i+\beta x_j$ to obtain the two-by-two constraint. The selected edge is restored exactly, providing its unit diagonal. For sufficiency factor each $R^e$ as a Gram matrix of real vectors $t_i^e$. The two-by-two inequalities say that the linear map of each source plane to the span of $t_i^e,t_j^e$ is contractive in Euclidean norm. Singular-vector decomposition reduces it to two scalar contractions; dephasing maps of the form
\[
D_{W,\lambda}(z)=\tfrac{1+\lambda}{2}z+
\tfrac{1-\lambda}{2}WzW
\]
fix $W$ and contract anticommuting directions by $\lambda$. Combining two such dephasings and a faithful Clifford-plane representation gives a UCP map of each chart. On the selected edge the plane map is isometric and its UCP realization can be chosen faithful multiplicative. The direct sum over all selected edges reflects every edge's matrix order in its own faithful summand while all interface images agree. Isolated vertices require their own faithful components. Thus edge-indexed witnesses need not be a single common Gram completion. This is a real all-matrix-order result rather than a finite moment relaxation. Abstract projection diagrams forgetting transition/multiplication data are horizontal sums and always realize in $\mathbb C^2$. These conclusions separate matrix-order, sharp-algebra and purely qualitative partial-sum goals. The theorem does not settle arbitrary local operator systems or unrestricted EA diagrams. The research obligation is to obtain corresponding faithful gluing invariants beyond marked binary charts.

\section{Conclusion: established and unresolved boundaries}
\begin{center}
\small
\begin{tabular}{p{.25\linewidth}p{.32\linewidth}p{.32\linewidth}}\hline
Question & Established mechanism & Residual obligation\\\hline
Partial sum recognition&Check table axioms; induced order and complement determine domain&Free presentation and unrestricted partial theories\\
Strong finite ordinary effect embedding&Order-determining states; rational LP; diagonal model&Marked sharp labels, minimal dimension, specified state families\\
Convex representation&Ordered real cone; state duality with closed cone&Matrix positivity and physical representations\\
Homogeneous reconstruction&TRT sharp--meager fibers and decomposition&Reconstruct linear relations from intrinsic sharp data\\
Measurement refinement&Möbius witness in interval EA; fixed-dimension SDP&Uniform noncommutative gluing across arbitrary tree interfaces\\
Complete objects&Conditional MacNeille and block criteria&Unrestricted faithful completion\\
Composite&Universal EA tensor; possible collapse; cone tensor distinction&Faithful physical composite under specified local constraints\\
Quantum information&Steering/measurement map and robustness SDPs&Dimension-uniform witness extraction\\\hline
\end{tabular}
\end{center}
The survey's principal methodological conclusion is that the category of EAs supplies a rich partial-algebra framework, but strong representation, sharp reconstruction, matrix order, statistical simulation and compositional structure are not interchangeable. Quantitative certifiability merits particular attention: exact LP recognition of finite bare EA embedding does not extend by terminology to a decision procedure for finite sharp operator representations. A future general theorem must close one of the explicit residual implications above.

\end{document}